\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\title[Counterexamples to a conjecture of Terai and Fujita]{Infinitely Many Counterexamples to a Conjecture of Terai and Fujita}
\author{Caiwu Gu}
\address{Institute of Mathematical Sciences, ShanghaiTech University, Shanghai 201210, China}
\email{gucw2025@shanghaitech.edu.cn}
\hypersetup{pdftitle={Infinitely Many Counterexamples to a Conjecture of Terai and Fujita},pdfauthor={Caiwu Gu}}
\begin{document}
\begin{abstract}
Terai and Fujita conjectured that an exponential Diophantine equation associated with a primitive Pythagorean triple has only two positive integer solutions outside two exceptional cases. We show that this conjecture has infinitely many counterexamples with both exponents equal to three. Moreover, the ratios of the parameters of these counterexamples are dense in the interval $(1,\infty)$. The proof uses the odd multiples of a rational point of infinite order on an elliptic curve. We also give an explicit construction and a numerical example.
\end{abstract}
\maketitle

\section{Introduction}
Let $u>v$ be coprime positive integers of opposite parity. Consider the exponential Diophantine equation
\begin{equation}\label{eq:general}
 x^2+(2uv)^m=(u^2+v^2)^n,
 \qquad x,m,n\in\N.
\end{equation}
The triples $(u-v,1,1)$ and $(u^2-v^2,2,2)$ are always solutions of \eqref{eq:general}.

\medskip\noindent\textbf{Background.}
In 2022, Terai and Fujita \cite{TF} conjectured that these are the only positive integer solutions if
\begin{equation}\label{eq:exceptions}
 (u,v)\ne(244,231),\qquad 3u^2-8uv+3v^2\ne-1.
\end{equation}
The excluded pair $(244,231)$ admits a solution with $m=n=3$ and $x=2540161$. The authors proved their conjecture in several special cases.

\medskip\noindent\textbf{Result.}
We prove that even the case $m=n=3$ yields infinitely many counterexamples.

\begin{theorem}\label{thm:main}
For every nonempty open interval $I\subset(1,\infty)$, there exist infinitely many pairs of coprime positive integers $u>v$ of opposite parity such that $u/v\in I$, \eqref{eq:exceptions} holds, and
\begin{equation}\label{eq:cubic}
 x^2+(2uv)^3=(u^2+v^2)^3
\end{equation}
has a solution $x\in\N$.
\end{theorem}

\medskip\noindent\textbf{Proof overview.}
We transform \eqref{eq:cubic} into a quartic equation using the sum and difference of $u$ and $v$. The quartic equation gives rational points on the elliptic curve $Y^2=X^3+3X$. We show that the odd multiples of $(1,2)$ have square $X$-coordinates with odd numerators and denominators. The density of these points in the real locus then gives the desired integer solutions.

\medskip\noindent\textbf{Organization.}
Section~2 gives the arithmetic reduction. Section~3 studies rational points on the elliptic curve. Section~4 proves Theorem~\ref{thm:main} and gives an explicit counterexample.

\section{Reduction to an elliptic curve}
Put $a=u-v$ and $b=u+v$. We use the following description of the solutions of \eqref{eq:cubic}.

\begin{lemma}\label{lem:reduction}
The positive integer solutions $(u,v,x)$ of \eqref{eq:cubic} with $u>v$, $\gcd(u,v)=1$ and $u\not\equiv v\pmod 2$ correspond bijectively to pairs of coprime odd positive integers $a<b$ for which $a^4+3b^4$ is a square. If $c$ is the positive square root of $a^4+3b^4$, the correspondence is given by
\begin{equation}\label{eq:map}
 u=\frac{b+a}{2},\qquad v=\frac{b-a}{2},\qquad x=\frac{ac}{2}.
\end{equation}
\end{lemma}

\begin{proof}
The integers $a=u-v$ and $b=u+v$ are positive and odd. A common divisor of $a$ and $b$ divides $2u$ and $2v$, so $\gcd(a,b)=1$. Conversely, coprime odd positive integers $a<b$ give positive integers $u>v$ by \eqref{eq:map}. A common divisor of $u$ and $v$ divides both $a$ and $b$. Also, $u+v=b$ is odd. Thus $u$ and $v$ are coprime and have opposite parity.

Since $u^2+v^2=(b^2+a^2)/2$ and $2uv=(b^2-a^2)/2$, we have
\begin{equation}\label{eq:identity}
 (u^2+v^2)^3-(2uv)^3=\frac{a^2(a^4+3b^4)}4.
\end{equation}
If \eqref{eq:cubic} holds, then $a^4+3b^4=(2x/a)^2$. An integer that is the square of a rational number is the square of an integer. Hence $c=2x/a$ is a positive integer. Conversely, if $a^4+3b^4=c^2$, then $c$ is even since $a$ and $b$ are odd. Thus $x=ac/2$ is a positive integer, and \eqref{eq:identity} gives \eqref{eq:cubic}.
\end{proof}

Dividing $a^4+3b^4=c^2$ by $b^4$ gives the quartic equation $s^2=r^4+3$, where $r=a/b$ and $s=c/b^2$. The substitution
\[
 X=r^2,\qquad Y=rs
\]
gives the elliptic curve
\begin{equation}\label{eq:E}
 E:\quad Y^2=X^3+3X.
\end{equation}
Conversely, a rational point $(X,Y)$ on $E$ with $X=r^2>0$ gives $s=Y/r$ and $s^2=r^4+3$. If $r=a/b\in(0,1)$ is written in lowest terms with $a,b$ odd and positive, then $(b^2s)^2=a^4+3b^4$. Therefore $c=b^2|s|$ is an integer, and Lemma~\ref{lem:reduction} applies.

The second condition in \eqref{eq:exceptions} can be expressed as
\begin{equation}\label{eq:exception}
 3u^2-8uv+3v^2=\frac{7a^2-b^2}{2}.
\end{equation}

\section{Odd multiples of a rational point}
Let $O$ be the identity of $E$ and let $P=(1,2)\in E(\Q)$. We write $X(Q)$ and $Y(Q)$ for the coordinates of a point $Q\ne O$. Let $\Z_{(2)}$ denote the ring of rational numbers with odd denominator. Its units are the rational numbers whose numerator and denominator are odd in lowest terms.

\begin{lemma}\label{lem:odd}
The point $P$ has infinite order. For every positive odd integer $k$, the coordinate $X(kP)$ is the square of a positive rational number $r_k$ that is a unit of $\Z_{(2)}$. The numbers $r_k$ are pairwise distinct.
\end{lemma}

\begin{proof}
The doubling formula gives
\[
 2P=\left(\frac14,-\frac78\right).
\]
By the Nagell--Lutz theorem (see \cite[Chapter VIII]{Sil}), every nonidentity rational torsion point of the integral short Weierstrass model \eqref{eq:E} has integer coordinates. Since $2P$ does not, $P$ has infinite order.

We prove the assertion about $X(kP)$ by induction, starting with $X(P)=1$. Put $T=2P$ and suppose that $Q=kP$ for a positive odd integer $k$ satisfies the assertion. Write $X=X(Q)$ and $Y=Y(Q)$. The points $Q$ and $T$ have different $X$-coordinates: equality would imply $kP=\pm 2P$, which is impossible. Let the line through $Q$ and $T$ have equation $Y=\lambda X+\mu$. Substitution into \eqref{eq:E} gives a monic cubic with constant term $-\mu^2$. Its roots are the $X$-coordinates of $Q$, $T$ and $-(Q+T)$. Therefore
\[
 X(Q)X(T)X(Q+T)=\mu^2.
\]
Since $P$ has infinite order, $Q+T=(k+2)P\ne O$ and $X(Q+T)\ne0$, as $(0,0)$ has order two. As $X(Q)$ and $X(T)=1/4$ are nonzero rational squares, $X(Q+T)$ is a nonzero rational square.

It remains to check its parity. By the induction hypothesis, $X\in\Z_{(2)}^\times$. Since $Y^2=X^3+3X$, we have $Y\in\Z_{(2)}$. The addition formula gives
\begin{align*}
 X(Q+T)
 &=\left(\frac{Y+7/8}{X-1/4}\right)^2-X-\frac14\\
 &=\frac{4X^2+49X+28Y+12}{(4X-1)^2}.
\end{align*}
The second equality follows from $Y^2=X^3+3X$. Both the numerator and the denominator in the last expression reduce to $1$ modulo $2$ in $\Z_{(2)}$. Thus $X(Q+T)$ is a unit of $\Z_{(2)}$. Its positive rational square root is also a unit. This completes the induction.

Finally, if $r_k=r_l$ for positive odd integers $k$ and $l$, then $kP=\pm lP$ because the two points have the same $X$-coordinate. Since $P$ has infinite order, this implies $k=l$.
\end{proof}

\begin{lemma}\label{lem:density}
The points $(2j+1)P$, for $j\geq0$, are dense in $E(\R)$. In particular, every nonempty open subinterval of $(0,\infty)$ contains infinitely many of the numbers $r_{2j+1}$ from Lemma~\ref{lem:odd}.
\end{lemma}

\begin{proof}
The real points of a nonsingular projective elliptic curve form a compact one-dimensional Lie group. Here the polynomial $X^3+3X$ has exactly one real root. The two real branches of \eqref{eq:E} meet at $(0,0)$ and at $O$, so $E(\R)$ is connected. A connected compact one-dimensional Lie group is isomorphic to $\R/\Z$.

Under such an isomorphism, $2P$ corresponds to an irrational element of $\R/\Z$, since $P$ has infinite order. Its nonnegative multiples are dense in $\R/\Z$. Translating by $P$ shows that the points $P+2jP$ are dense in $E(\R)$. The same argument applies to every tail of this sequence.

For a nonempty open interval $J\subset(0,\infty)$, the set of points with finite coordinate $X>0$ and $\sqrt{X}\in J$ is nonempty and open in $E(\R)$. Thus it contains infinitely many of the odd multiples of $P$. Lemma~\ref{lem:odd} gives the last assertion.
\end{proof}

\section{Proof of the main theorem and explicit construction}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The map
\[
 (0,1)\longrightarrow(1,\infty),\qquad r\longmapsto\frac{1+r}{1-r}
\]
is a homeomorphism. Choose a nonempty open interval $J$ whose closure lies in the inverse image of $I$ and does not contain $1/\sqrt7$. There is a constant $\delta>0$ such that $|7r^2-1|\geq\delta$ for $r\in J$.

By Lemmas~\ref{lem:odd} and \ref{lem:density}, infinitely many distinct positive rational numbers $r_k=a_k/b_k$ lie in $J$, where $a_k,b_k$ are coprime odd positive integers. By the reduction in Section~2, each such number gives a solution $(u,v,x)$ of \eqref{eq:cubic} with $u/v\in I$. These pairs $(u,v)$ are distinct because $r_k=(u-v)/(u+v)$.

If the second equality excluded in \eqref{eq:exceptions} holds for one of these pairs, then \eqref{eq:exception} gives
\[
 2=|7a_k^2-b_k^2|=b_k^2|7r_k^2-1|\geq\delta b_k^2.
\]
Only finitely many reduced fractions in $(0,1)$ have denominators bounded by $\sqrt{2/\delta}$. Removing these pairs and the single pair $(244,231)$ leaves infinitely many pairs satisfying all the conditions of the theorem.
\end{proof}

\begin{theorem}\label{cor:construct}
The following procedure produces infinitely many counterexamples to the conjecture of Terai and Fujita. For each positive odd $k$, compute $kP=(X_k,Y_k)$ and write $\sqrt{X_k}=a_k/b_k$ in lowest terms. Whenever $1/2<a_k/b_k<1$, set
\[
 u_k=\frac{b_k+a_k}{2},\quad v_k=\frac{b_k-a_k}{2},\quad
 x_k=\frac{b_k^3|Y_k|}{2}.
\]
Then $(u_k,v_k,x_k)$ satisfies \eqref{eq:cubic} and \eqref{eq:exceptions}, with $u_k>3v_k$.
\end{theorem}

\begin{proof}
The integrality of these expressions follows from Lemma~\ref{lem:reduction}, using $c=b_k^2|Y_k|/(a_k/b_k)$. The condition $a_k/b_k>1/2$ implies $u_k/v_k>3$ and $7a_k^2-b_k^2>0$. Hence neither exceptional case occurs. Lemma~\ref{lem:density} shows that the procedure gives infinitely many distinct pairs.
\end{proof}

For completeness, the first few relevant multiples can be computed by repeated addition of $2P$. In particular,
\[
 \sqrt{X(5P)}=\frac{13}{475},\qquad
 \sqrt{X(11P)}=\frac{10962489040931}{11690411959381}.
\]
The former recovers the pair $(244,231)$ noted by Terai and Fujita. The latter lies in $(1/2,1)$ and yields the counterexample
\begin{align*}
 u&=11326450500156,\\
 v&=363961459225,\\
 x&=1455111729985386634398157469861065545791.
\end{align*}
In particular, the conjecture fails even for pairs with $u>3v$. No assertion about the smallest counterexample is needed for the proof.

\medskip\noindent\textbf{AI declaration.}
This manuscript was generated by AI under the guidance of the author.


\begin{thebibliography}{9}
\bibitem{TF} N. Terai and Y. Fujita, On exponential Diophantine equations concerning Pythagorean triples, \emph{Publ. Math. Debrecen} \textbf{101} (2022), 147--168. \href{https://doi.org/10.5486/PMD.2022.9213}{doi:10.5486/PMD.2022.9213}.
\bibitem{Sil} J. H. Silverman, \emph{The Arithmetic of Elliptic Curves}, 2nd ed., Graduate Texts in Mathematics, vol. 106, Springer, New York, 2009. \href{https://doi.org/10.1007/978-0-387-09494-6}{doi:10.1007/978-0-387-09494-6}.
\end{thebibliography}
\end{document}